\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.10in,top=0.88in,bottom=0.92in]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,array}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{xcolor,placeins}
\definecolor{inkblue}{RGB}{30,68,98}
\usepackage[colorlinks,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Exact Prime Spectra of Rank Logic for Finite-Domain and Valued CSPs},pdfauthor={Qian Peng and Peiwei Wu}}
\newtheorem{mainthm}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\CSP}{\operatorname{CSP}}
\newcommand{\VC}{\operatorname{ThrVCSP}}
\newcommand{\FPR}{\mathrm{FPR}}
\newcommand{\FPS}{\mathrm{FPS}}
\newcommand{\FPC}{\mathrm{FPC}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\E}{\mathbb E}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Exact Prime Spectra of Rank Logic for\\ Finite-Domain and Valued CSPs}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.
ORCID \href{https://orcid.org/0009-0009-2486-2485}{0009-0009-2486-2485}.}
\qquad Peiwei Wu\thanks{ORCID \href{https://orcid.org/0009-0008-3096-1669}{0009-0008-3096-1669}.}}
\date{7 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For a finite relational core \(C\), let \(S(C)\) be the set of primes \(p\) for which \(C\)
pp-constructs ternary inhomogeneous equations over \(\F_p\). We prove that its CSP is definable
in finitary rank logic with characteristics in \(\Omega\) exactly when \(C\) has a
weak near-unanimity (WNU) polymorphism and
\(S(C)\subseteq\Omega\). On such a core, an arity \(l\ge3\) admits a WNU precisely when
no prime in \(S(C)\) divides \(l\). A nonempty spectrum suffices for a counting-free solvability
sentence. The proof represents local marginals on an auxiliary permutation group using the
characteristics of the abelian fibres that control lifting. For a general-valued threshold CSP,
the criterion is a cyclic fractional polymorphism together with the required primes of feasibility
on the valued core with all singleton pins. A four-element language shows how a prime can disappear
when the pins are omitted.
\end{abstract}

\section{Which characteristics does a template require?}\label{sec:intro}
A ternary linear system over \(\F_3\) can be decided on an unordered input by a rank comparison in
characteristic three. Even allowing every other prime leaves this problem undefinable in finitary rank logic.
For a general template, the same lower bound applies whenever its relations can express the ternary system by
a primitive positive construction. The question is whether every necessary characteristic arises this way.

Fix a finite relational template \(B\) of finite signature. Its core \(C\) is a retract whose endomorphisms
are automorphisms, unique up to isomorphism. The problem \(\CSP(B)\) asks whether a finite input of the same
signature maps homomorphically to \(B\). A primitive positive (pp) formula uses existential quantification,
conjunction, equality and relational atoms. A template pp-constructs another if a pp-definable finite power of
the first is homomorphically equivalent to the second. We write
\[
 L_p=(\F_p;(R^p_k)_{k\in\F_p}),\qquad
 R^p_k(x,y,z)\ \Longleftrightarrow\ x+y-z=k,\qquad
 S(C)=\{p:C\text{ pp-constructs }L_p\}.
\]
A weak near-unanimity (WNU) operation is idempotent and has the same value on all placements of a single
exception among otherwise equal inputs. We take WNU arities to be at least three. On a finite idempotent
algebra, the existence of a WNU term, a Taylor term and a cyclic term of some arity at least two are
equivalent \cite{cyclic,zhuks}.

Write \(\FPR_\Omega\) for fixed-point logic with counting and the rank operators over the fixed fields
\(\F_p\), \(p\in\Omega\). Every sentence mentions finitely many primes, even if \(\Omega\) is infinite. In
particular \(\FPR_\varnothing=\FPC\). Our positive relational sentences use only fixed points, first-order
operations and Boolean-matrix solvability tests over the specified fields. We use \(\FPS\) for the
corresponding solvability notation.

\begin{mainthm}[Relational spectrum]\label{th:crisp}
For every \(B,C\) as above and every set of primes \(\Omega\),
\[
 \CSP(B)\in\FPR_\Omega
 \quad\Longleftrightarrow\quad
 C\text{ has a WNU polymorphism and } S(C)\subseteq\Omega .
\]
Suppose \(C\) admits a WNU polymorphism. Then \(S(C)\subseteq\{p:p\le |C|\}\). If \(S(C)=\varnothing\), the
template has bounded width. If \(S(C)\ne\varnothing\), one counting-free \(\FPS_{S(C)}\) sentence on unordered
structures suffices. Its matrices have entries in \(\{0,1\}\) and all right-hand sides are one. It also gives
a counting-free rank test in the same characteristics.
\end{mainthm}

Consider three fibre variables \(z_1,z_2,z_3\) over \(\F_2\) and a common quotient bit \(q\).
They are subject to
\[
 z_2-z_1=q,\qquad z_3-z_2=0,\qquad z_1-z_3=0.
\]
Each row allows either value of \(q\). Adding the three rows forces \(q=0\), and then
\(z_1=z_2=z_3=0\) is a lift. In a larger instance, we likewise need a single choice of fibre
coordinates that works on every row. Section~\ref{sec:central} identifies the obstruction to making
such a choice and uses local tables to find a quotient solution whose obstruction vanishes.

When \(\Omega=\varnothing\), Theorem~\ref{th:crisp} recovers the bounded-width classification.
For finite templates, bounded width is equivalent to excluding every prime-field \(3\)-LIN obstruction
\cite[Theorem~47]{bkw}, and to definability in \(\FPC\)
\cite[Theorem~1.1]{br}. When such obstructions occur, the unrestricted rank dichotomy of Peng and Wu
\cite[Theorems~1.1--1.3]{rank} supplies all primes up to the core size. That bound is optimal over
templates of bounded size, and the same paper identifies the exact set for a family of \(A_5\)-coset
templates. Theorem~\ref{th:crisp} determines the necessary and sufficient set for each template.
Corollary~\ref{cor:singleprime} gives a finite test for each of its primes.

The earlier upper bound uses the orders of auxiliary permutation groups. A six-element template
in Section~\ref{sec:checks} illustrates the difficulty with those orders. For one choice of quotient
the auxiliary group has order two, although characteristic three alone decides the CSP.
We use a satisfiable group instance to represent the marginals of quotient solutions. The central
fibre equations then determine the coefficient primes. Section~\ref{sec:group} gives the finite-group
moment argument of Wu and Peng \cite[Theorem~1.2(1)]{moments}, and Section~\ref{sec:digits} extends it
to tables supplied directly modulo a composite integer. Sections~\ref{sec:central} and~\ref{sec:width}
apply the representation at a width fixed by the template.

For valued problems, Dawar and Wang classified finite-valued languages in \(\FPC\) \cite{dw}.
Wang's general-valued threshold classification allows hard constraints and characterizes
\(\FPC\)-definability by bounded width of the supported operations
\cite[Theorem~4.1]{wang}. Theorem~\ref{th:valued} determines which characteristics suffice for each
language when rank operators are available, using the general-valued algorithm of Kolmogorov,
Krokhin and Rol\'inek \cite{kkr}. The choice of core matters here. In
Proposition~\ref{prop:four} every unpinned feasibility instance admits a constant fallback
assignment, yet a zero threshold forces the variables into \(\F_3\). Naming the elements of
the valued core retains the field equations that the constant assignment conceals.

\section{Affine obstructions and the arity of a WNU}\label{sec:arity}
Write \(C^+\) for the expansion of \(C\) by its singleton relations. A finite core pp-constructs
this expansion \cite{reflections}.

The presentations of the affine obstruction agree under pp-construction. In \(L_p\), \(R^p_k(x,x,x)\) pins
\(x=k\). In the presentation with all rows \(x+y+z=t\), a unary endomorphism has the form \(x\mapsto x+c\)
with \(3c=0\), as seen by fixing two entries, so this is a core and pp-constructs its expansion by constants
\cite{reflections}. If \(P_k\) denotes \(x+y+z=k\), then with zero named \(R^p_k(x,y,z)\) is
\(\exists u\,[P_0(z,u,0)\land P_k(x,y,u)]\), and the same formula with \(R^p\) in place of \(P\)
defines \(P_k\). Every coset of a subgroup of \(\F_p^a\), \(1\le a\le3\), is an intersection
of linear equations, expressible by iterated addition and pins. Conversely each \(R^p_k\) is such a coset.
This also proves mutual pp-constructibility with the template \(T_{C_p,3}\) of all these cosets and with the
constant expansions.

\paragraph{Lower bound.}
Fixed pp-constructions give unordered logical reductions preserving each allowed characteristic. One may use
the fixed gadgets with variable identifications implemented by definable equivalence closure, or the Datalog
reductions with disjoint unions of Dalmau and Opr\v{s}al \cite{do}. On the Cai--F\"urer--Immerman (CFI) structures for \(p\), Gr\"adel
and Pakusa separate solvability in characteristic \(p\) from rank in any set of other characteristics
\cite[Theorem 3 in the preprint, Theorem 3.3 in the journal]{gp}. The parameter-free first-order
interpretation of \cite[Lemma 4.1]{rank} uses the order of base vertex and incidence classes there to express
the relevant sums by ternary partial sums. Its output is an unordered \(T_{C_p,3}\) instance. Thus every
sentence deciding \(\CSP(C)\) must mention every \(p\in S(C)\). If \(C\) has no WNU, the finite-core Taylor
criterion gives a pp-construction of \(K_3\), and \(K_3\) pp-constructs every \(L_p\) \cite{reflections,zhuks}. In this case \(S(C)\) contains every prime. Choosing a prime outside the finite
syntax of a proposed sentence excludes even unrestricted finitary rank logic. Finally, homomorphic equivalence
gives \(\CSP(B)=\CSP(C)\).

If \(C\) is empty, require an empty input universe and preservation of all true nullary facts. If \(C\) is a
singleton, forbid each input fact whose unique image is absent, including nullary facts. These are first-order
tests. Both cores satisfy the WNU identities and have empty spectrum by the lower bound.

\begin{lemma}[WNU arities of a core]\label{lem:arity}
Let \(C\) be a finite core admitting a WNU polymorphism, and put
\(P(n)=\{p\le n:p\text{ prime}\}\) for \(n=|C|\). Then \(S(C)\subseteq P(n)\), and for every \(l\ge3\),
\[
 C^+\text{ has an \(l\)-ary WNU polymorphism}
 \quad\Longleftrightarrow\quad
 p\nmid l\text{ for every }p\in S(C).
\]
\end{lemma}
\begin{proof}
First suppose \(C\) pp-constructs \(L_p\). An \(l\)-ary WNU on \(C^+\) acts coordinatewise
on a pp-power of \(C\), and transfers across a homomorphic equivalence to \(L_p\).
Indeed, \(L_p\) is a core, so the two homomorphisms can be chosen to compose to the identity
on \(L_p\). Every polymorphism of \(L_p\) fixes constants, and the row \(x+y=z\) makes it
additive. It is therefore linear over \(\F_p\), with coefficients summing to one.
The WNU identities make its coefficients equal to a common \(a\), so \(la=1\) in \(\F_p\).
In particular \(p\nmid l\).

Conversely, suppose there is no WNU of arity \(l\). We may assume \(n\ge2\), since on the
empty or singleton core the unique operation of each positive arity is a WNU.
Work in the algebra of the idempotent polymorphisms of \(C\), equivalently the polymorphisms
of \(C^+\). By Zhuk's fixed-arity theorem \cite[Theorem~4.13]{zhuks}, this algebra has either
an essentially unary section of size at least two or a \(p\)-affine section for some prime
\(p\mid l\). Here a section is a homomorphic image of a subalgebra. The Taylor term rules
out the essentially unary alternative. It remains to see why the affine section puts \(p\)
in \(S(C)\).

By \cite[Lemma~4.11]{zhuks}, there are a subuniverse \(D\), a surjection
\(\phi:D\to\F_p^\ell\) with \(\ell>0\), and the invariant relation
\[
 B(x,y,z,t)\quad\Longleftrightarrow\quad
 (x,y,z,t)\in D^4\ \text{ and }\ \phi(x)+\phi(y)=\phi(z)+\phi(t).
\]
Finite-domain Pol--Inv gives a pp-definition of \(B\) in \(C^+\), and \(D(x)\) is given by
\(B(x,x,x,x)\). Choose a nonzero \(u\in\F_p^\ell\) and representatives \(\phi(c_k)=ku\).
The formula
\[
       \exists t\,\bigl(B(x,y,t,c_0)\land B(t,c_0,z,c_k)\bigr)
\]
defines the pullback of \(X+Y-Z=ku\). A linear functional taking \(u\) to one, composed
with \(\phi\), maps these rows to \(L_p\). Elements outside \(D\) occur in no row and can
be sent anywhere. In the other direction, \(k\mapsto c_k\) preserves each row of \(L_p\).
This gives a pp-construction of \(L_p\) from \(C^+\), and hence from \(C\).

Finally, if \(p\in S(C)\), the first paragraph excludes a WNU of arity \(p^2\). At this
arity the only possible affine section in Zhuk's theorem has characteristic \(p\).
It has at least \(p\) elements and is a section of an algebra on \(n\) elements. Thus \(p\le n\).

One can apply the fixed-arity theorem to a finite signature here as well. Retain a Taylor
operation and one violating operation for each noninvariant relation of arity at most four.
This finite reduct has the same ternary and quaternary invariants, the arities of the two
blockers in condition~(3) of \cite[Theorem~4.13]{zhuks}.
\end{proof}

\begin{cor}[A test for a single prime]\label{cor:singleprime}
For a WNU core \(C\), a prime \(p\) and any \(k\ge1\) with \(p^k\ge3\),
\[
 p\in S(C)\quad\Longleftrightarrow\quad
 C^+\text{ has no WNU polymorphism of arity }p^k .
\]
In particular, one may test \(m_2=4\) and \(m_p=p\) for each odd prime \(p\).
\end{cor}
\begin{proof}
The only prime dividing \(p^k\) is \(p\), so the equivalence follows from Lemma~\ref{lem:arity}.
\end{proof}

For a WNU core on \(n\) elements this gives a finite search. For each prime \(p\le n\),
test the \(m_p\)-ary operation tables for preservation of the relations of \(C^+\) and for the
WNU identities. A table has \(n^{m_p}\) entries. The lower limit on arity matters even on two
elements. On the Boolean template with disequality and both singletons, majority on the first
three inputs is a WNU in every arity \(l\ge3\). A commutative binary operation sends the two
tuples \((0,1),(1,0)\) to a diagonal tuple and so cannot preserve disequality.

If \(S(C)=\varnothing\), Lemma~\ref{lem:arity} gives a WNU in every arity at least three.
The bounded-width characterization \cite{bk,zhuks} then gives a local consistency decision
procedure in fixed-point logic. If \(S(C)=P(n)\), the upper bound of \cite{rank} already
gives the required sentence. For the rest of the relational proof assume that \(S(C)\) and
\(T=P(n)\setminus S(C)\) are both nonempty. We need a WNU whose arity is divisible by every
prime in \(T\). Take
\[
 s=\begin{cases}
       4,&T=\{2\},\\
       \displaystyle\prod_{q\in T}q,&\text{otherwise}.
    \end{cases}
\]
Then \(s\ge3\) and its prime divisors lie in \(T\), so Lemma~\ref{lem:arity} supplies this WNU.

\section{Local moments on finite groups}\label{sec:group}
Consider a satisfiable instance with variable set \(X\), where each variable \(x\) ranges over a group \(G_x\)
in a fixed finite catalogue \(\mathcal G\). A primitive constraint on a scope \(A\) is a left coset of a
subgroup of \(\prod_{x\in A}G_x\). Repeated arguments are handled by taking the inverse image along the
diagonal. Let \(H\) denote the solution set and \(H_U=\pr_U H\). A \emph{table} (or measure) on \(H_U\) with coefficients
in a ring \(R\) is any function \(H_U\to R\). Marginalization sums over the fibres of the restriction map.
Tables are compatible through width \(b\) if all inclusions of contexts of size at most \(b\) give these
marginals. The table on the empty context specifies the mass.

A tuple satisfying all constraints visible on \(U\) may fail to
extend to a solution. The following theorem requires the true projection \(H_U\). Pinning in the quotient will
supply exactly this hypothesis in Section~\ref{sec:central}.

\begin{mainthm}[Finite-group moments, Wu--Peng {\cite[Theorem~1.2(1)]{moments}}]\label{th:moment}
Fix \(\mathcal G\), a prime \(p\), a primitive arity bound \(r\ge1\) and a target width \(d\ge1\). There is a
width \(B_{p,r}(d)\ge d\) such that any compatible system of \(\F_p\)-tables on the true projections through
that width has a single \(\F_p\)-measure on \(H\) with all its marginals through width \(d\). The mass is
arbitrary and the width is independent of the number of variables.
\end{mainthm}

\subsection{A dual criterion and products}
For a finite solution set \(S\) and a field \(K\), let \(V_U(S)\subseteq K^S\) consist of the functions read
on \(S_U\). For \(f\in V_U(S)\) write \(\lambda_U(f)\) for its integral against \(\lambda_U\). Simultaneous
representation at width \(d\) is equivalent to
\begin{equation}\label{eq:dual}
  \sum_A f_A=0\ \text{ on } S,\quad f_A\in V_A(S),\quad |A|\le d
  \quad\Longrightarrow\quad \sum_A\lambda_A(f_A)=0 .
\end{equation}
Indeed, the summation map from the direct sum of the local function spaces has image \(\sum_A V_A(S)\). The
implication annihilates its kernel, so evaluation on the local tables descends to a functional on that image.
Extend it to \(K^S\). Its values on the point indicators are the weights of the required measure. Conversely
every global measure annihilates each such identity.

\begin{lemma}[A basis read on projections]\label{lem:product}
Suppose \(S_U\simeq T_U\times L_U\) for every \(U\), including \(X\), by bijections commuting with
restriction. Suppose each \(V_A(L)\), \(|A|\le d\), is spanned by a subset of a single basis of \(K^L\). If
width \(\ell\ge d\) suffices for representation on \(T\) at width \(d\), then \(\ell+d\) suffices on \(S\).
\end{lemma}
\begin{proof}
In \eqref{eq:dual} write \(f_A(t_A,l_A)=\sum_g h_{A,g}(t_A)g(l)\) using only the basis elements readable on
\(A\). Independence on the full product gives \(\sum_Ah_{A,g}=0\) on \(T\) for every \(g\). Choose one reader
\(A_g\) of size at most \(d\) for each occurring \(g\). On \(U\cup A_g\) multiply the table by \(g(l_{A_g})\)
and project to \(T_U\). These tables are compatible through \(\ell\). On \(A\cup A_g\) the two readings of
\(g\) agree because each tuple is a true projection. Applying \eqref{eq:dual} on \(T\) to the weighted tables,
then summing over \(g\), proves the result.
\end{proof}

In particular, suppose \(L=\prod_j\Lambda_j\) is a list of independent parameters and each \(x\) reads the
parameters in \(J_x\). Put \(J_U=\bigcup_{x\in U}J_x\). Tensor the constant function and all but one point
indicator in each factor. The resulting basis elements supported on \(J_U\) span all functions readable on
\(U\), over any field.

Two further transfer rules clarify the role of these bijections. For a product of two general factors with
respective bounds \(\ell_1,\ell_2\) at \(d\), width \(d+\max(\ell_1,\ell_2)\) suffices. Pair local tests
\(u_A,v_D\) by their joint expectation on \(A\cup D\). Fixing \(v_D\) and weighting larger contexts by it
gives compatible tables on the first factor, so the pairing kills every identity among the \(u_A\). Fixing
\(u_A\) proves the same for the other factor. The pairing defines a functional on the tensor product of the
two local spans, a subspace of the full function space. Extend this functional. Products of local point
indicators recover every requested marginal. Also, if coordinate maps \(i:S\to T\) and \(a:T\to S\) satisfy
\(ai=1_S\), sending the tables along \(i\) and a representing measure back along \(a\) proves the property on
\(S\).

\subsection{Removing nonabelian chief factors}
Translate by the inverse of a fixed solution in each coordinate. Now \(H\le\prod_xG_x\) and all constraints
are subgroups. Replacing \(G_x\) by \(H_x\) and each constraint on \(A\) by \(H_A\) preserves the solution
set. Every element of \(H\) satisfies the tightened rows, and every tightened row implies the original row. A
nonabelian chief factor may occur diagonally across several coordinates, so choosing independent parameters at
individual variables would give incorrect projections.

For any finite group \(D\) construct a flag of subgroups as follows. Stop with the empty flag if \(D\) is
solvable. Otherwise choose a Sylow subgroup \(P\) for the least prime with a nonnormal Sylow subgroup and
continue in \(N_D(P)<D\). Such a prime exists since normality of all Sylow subgroups implies nilpotence. The
stabilizer of the ordered flag under conjugation is solvable by induction inside the normalizer. Every
automorphism of \(D\) carries the flag to a \(D\)-conjugate. First conjugate its Sylow subgroup back to \(P\),
then restore the remaining entries by conjugating inside \(N_D(P)\). Thus the orbit of flags is preserved
under ambient automorphisms.

\begin{lemma}[One semisimple layer]\label{lem:flag}
Write \(K_x=\pr_x K\). Suppose \(K\le N\) are normal in \(H\), \(K\) is solvable, \(K=H\cap\prod_xK_x\), and \(N/K\) is a product of
nonabelian simple groups. There are a subgroup \(B\le H\) and flag sets \(\Lambda_j\) such that, naturally in
\(U\),
\[
        H_U\simeq B_U\times\prod_{j\in J_U}\Lambda_j .
\]
Moreover \(B=H\cap\prod_x B_x\), \(H=NB\), and \(B\cap N\) is solvable.
\end{lemma}
\begin{proof}
The unary description of \(K\) embeds \(H/K\) in \(\prod_x H_x/K_x\). Conjugation permutes the simple direct
factors of \(N/K\). Let \(D_j\) be the product over one orbit. A normal subgroup of a direct product of
nonabelian simple groups is a subproduct. Commuting an element with a nontrivial component against that one
factor isolates a nontrivial commutator there, and its conjugates generate that factor. Consequently \(D_j\)
is minimal normal in \(H/K\). Its map to \(H_x/K_x\) is injective or trivial. Call \(j\) visible at \(x\) in
the injective case, and let \(J_x\) list these \(j\). Each \(j\) is visible somewhere. At a visible coordinate
the conjugation action of \(h\in H\) on \(D_j\) is determined by \(h_x\).

Let \(F_j\) be the flag in \(D_j\), \(\Lambda_j=D_j F_j\) its conjugacy orbit, and \(\lambda_j(h)=hF_j\). We
need representatives whose other coordinates do not record an invisible choice. In the preimage of \(D_j\) in
\(N\), take the stabilized term \(E_j\) of the derived series. Its image in \(D_j\) is all of \(D_j\), since
this group is perfect. At an invisible coordinate its image is perfect and is contained in the solvable group
\(K_x\), so it is trivial. For \(v_j\in\Lambda_j\) choose \(t_j(v_j)\in E_j\) inducing a conjugator taking
\(F_j\) to \(v_j\), with \(t_j(F_j)=1\). Put \(s(v)=\prod_jt_j(v_j)\) in a fixed order. The factors act
independently modulo \(K\), and \(s(v)_x\) depends only on visible labels.

Let \(B\) stabilize every \(F_j\). The inverse maps on full tuples are
\[
    h\longmapsto \bigl(s(\lambda(h))^{-1}h,\lambda(h)\bigr),
    \qquad (b,v)\longmapsto s(v)b .
\]
On \(U\), the visible flags are readable and determine \(s(v)_U\). Every local residual tuple extends to \(B\)
and every missing flag can be filled independently. These formulas therefore induce inverse maps on true
projections, with the stated naturality. If \(h_x\in B_x\) at every \(x\), every flag is fixed at some visible
coordinate, so \(h\in B\). The representatives lie in \(N\), giving \(H=NB\). Finally \((B\cap N)K/K\) lies in
the product of the solvable inner flag stabilizers, and its kernel in \(B\cap N\) is solvable.
\end{proof}

Choose an ascending chief series of each \(H_x\). Pad by repetitions and give each level index two successive
slots, one abelian and one nonabelian, putting the change at the slot of its type. There are at most
\(2\lceil\log_2\max(2,\max_x |G_x|)\rceil\) slots. With entries \(L_{ix}\), put \(N_i=H\cap\prod_x L_{ix}\).
The projection of \(N_i/N_{i-1}\) at \(x\) is normal in \(H_x/L_{i-1,x}\), hence trivial or the full chief
factor. An abelian slot is abelian. At a nonabelian slot the layer embeds subdirectly into the visible simple
factors, allowing diagonal identifications. Such a group is abstractly a product of simple groups. On deleting
the last factor, the kernel is normal in that simple factor and is either the full factor or trivial. In the
latter case the group is the graph of a surjection from the preceding product. The commuting normal images of
its factors show that exactly one maps onto the last simple group.

Maintain a residual subgroup \(J\le H\) surjecting onto \(H/N_{i-1}\), with \(K=J\cap N_{i-1}\) solvable.
Initially \(J=H\) and \(K=1\). Put \(N=J\cap N_i\). Then \(N/K\simeq N_i/N_{i-1}\), and
\(K=J\cap\prod_xL_{i-1,x}=J\cap\prod_xK_x\). At an abelian slot \(N\) is solvable by extension, so keep \(J\).
At a nonabelian slot apply Lemma~\ref{lem:flag} to \(J,K,N\). The new residual still surjects onto \(H/N_i\)
and has solvable intersection with \(N_i\). Each change is implemented by restricting the old primitive
constraints to unary subgroups. Hence their arity stays at most \(r\). At the last slot the entire residual
\(B\) is solvable. Composing the projection bijections puts all flags, from all slots, in \emph{one}
independent parameter product.

\subsection{Solvable groups and the polynomial certificate}
Fix the coefficient prime \(p\). Choose a Sylow \(p\)-subgroup \(P\) of \(B\) and a Hall \(p'\)-subgroup \(R\)
by Hall's theorem for solvable groups. Their coprime orders multiply to \(|B|\), so \(PR=B\) as sets. At every
\(U\), multiplication \(P_U\times R_U\to B_U\) is surjective by projection and injective by \(P_U\cap R_U=1\).
These are natural bijections. No normal complement is required. Restriction of the primitive rows to the
groups \(P_x\) defines \(B\cap\prod_xP_x=P\), since the intersection is a \(p\)-group containing a Sylow
subgroup.

For \(R\), average functions on the cosets of the normal kernel \(K_U=\ker(R\to R_U)\). The order of \(K_U\)
is invertible in \(\F_p\), and the image of the averaging idempotent is precisely \(V_U(R)\). Averaging
successively over two normal kernels gives the average over their product, since each product element has
\(|K_U\cap K_V|\) representations. The idempotents commute. Splitting successively into images and kernels
gives a common basis over \(\F_p\) itself.

It remains to represent moments on \(P\). Let \(\mathcal P\) be the finite catalogue of possible unary
\(p\)-subgroups, \(a_0=\max(r,d)\), and \(l_0=\max_{G\in\mathcal P}\log_p|G|\). The case \(l_0=0\) is
evaluation at one point. Choose central chief coordinates over \(\F_p\) for each unary group. Extend each test
\(f_A\) arbitrarily from \(P_A\) to its unary product. Interpolation by scalar point indicators gives a
polynomial of degree at most \(p-1\) in each scalar variable. The sum \(F\) representing a local identity has
the two bounds
\[
   \deg_{\rm group}F\le d\le a_0,\qquad
   \deg F\le d(p-1)l_0\le M_0:=\max(1,d(p-1)l_0).
\]
The first degree counts distinct original group variables in a monomial. The number of summands does not enter either bound.

Goel's Theorem 2.4(1), in the expanded version 2.11, page~12 of \cite{goel}, applies to a satisfiable coset
instance over \(\mathcal P\) of arity at most \(a_0\), and a vanishing polynomial of group-variable degree at
most \(a_0\) and total degree at most \(M_0\). It gives \(F=\sum_i Q_i A_i\), with \(A_i\) a field equation or
a defining polynomial of a primitive coset. Every monomial of \(Q_i\), \emph{together with all group variables
of \(A_i\)}, occupies at most \(k_{\rm NS}(\mathcal P,a_0,M_0)\) variables.

Here the input tables already have coefficients in \(\F_p\). To use the membership conclusion, define the
expectation of a monomial by the table on its group-variable support, extending linearly. Compatibility
computes the same expectation on any available containing context. Split each \(Q_i\) into monomials. On the
joint context of each multiplier monomial and \(A_i\), a field equation vanishes at every point. A constraint
polynomial vanishes on the true projection, since each tuple there extends to a global solution. Each product
thus has expectation zero. Summing gives \eqref{eq:dual}. The separate expectation clause for integer-affine
inputs in Goel's theorem is unnecessary.

Take a bound for \(P\) of \(\max(d,k_{\rm NS})\), then apply Lemma~\ref{lem:product} to the Hall factor and
once more to all the flags. This proves Theorem~\ref{th:moment} with the admissible bound
\[
       B_{p,r}(d)=\max(d,k_{\rm NS}(\mathcal P,a_0,M_0))+2d ,
\]
using evaluation at a point in the trivial case. All catalogues used here consist of subgroups of members of
the original fixed catalogue. The empty variable set contributes only its stated mass.

\section{From one digit to a fixed modulus}\label{sec:digits}
The modular conclusion of Wu and Peng \cite[Theorem~1.2]{moments} starts from compatible integer
tables. In the lifting problem, the input tables are already given modulo a fixed integer. Choosing arbitrary integer
representatives for their entries can destroy a marginal identity by a carry. Carries can instead be taken
\emph{after} a global field measure has been found.

\begin{lemma}[Modular moments]\label{lem:digit}
Fix the group catalogue and the primitive arity \(r\) of Theorem~\ref{th:moment}. For \(M=\prod_{p\mid
M}p^{a_p}>1\), compatible \(\Z/M\)-tables on true projections through width
\[
             b_M(d)=\max_{p\mid M} B_{p,r}^{\circ a_p}(d)
\]
admit a \(\Z/M\)-measure on the global solution set matching through \(d\). Mass at the empty context is included.
\end{lemma}
\begin{proof}
First work modulo \(p^a\). The case \(a=1\) is Theorem~\ref{th:moment}. Reduce the given tables modulo \(p\)
and find a global field measure matching them through \(d'=B_{p,r}^{\circ(a-1)}(d)\). Lift its \emph{global
coefficients} arbitrarily to \(\Z/p^a\), obtaining \(\widetilde\mu\). Through \(d'\), subtract the true
marginals of \(\widetilde\mu\) from the original tables. The resulting entries belong to \(p(\Z/p^a)\).
Multiplication by \(p\) gives an additive group isomorphism
\[
   \Z/p^{a-1}\ \longrightarrow\ p(\Z/p^a),\qquad
   [z]_{p^{a-1}}\longmapsto [pz]_{p^a}.
\]
Apply its inverse entrywise. Additivity preserves marginalization and zero entries off the true projections.
The divided tables can have any mass. By induction there is a measure \(\nu\) modulo \(p^{a-1}\) matching them
through \(d\). Then \(\widetilde\mu+p\nu\) has the required marginals modulo \(p^a\). For composite \(M\),
apply this argument to each component and use the Chinese remainder theorem separately at each point of the
global solution set. Projection sums commute with CRT. This construction requires no compatible integral lift
of the input.
\end{proof}

\section{Lifting across a central layer}\label{sec:central}
In the triangle of Section~\ref{sec:intro}, the sum around the cycle detects the obstruction to a lift.
For a general central quotient, each row imposes an equation in an abelian group.
A variable shared by several rows must receive the same fibre coordinate in all of them.
We first put the equations into coordinates, then show how local consistency produces a quotient
solution for which they can be solved simultaneously.

\begin{center}
\begin{minipage}{0.96\linewidth}\small
\begin{tabularx}{\linewidth}{@{}L{0.27\linewidth}Y@{}}
\toprule
Object & Passage to the next object\\
\midrule
\(B\longrightarrow C\longrightarrow w\) & Pass to the core. Choose a WNU whose arity is divisible by every excluded small prime.\\\addlinespace[2pt]
\(w\longrightarrow (Q_x,V_x)_x\) & Noncentral descent at fixed modulus leaves central fibres. The identity \(h'f(z)=z\) puts their primes in \(S(C)\).\\\addlinespace[2pt]
\(Q\longrightarrow E\longrightarrow H\) & A minimum-image idempotent \(e\) on quotient solutions gives permutation labels in \(\prod_x\Sym(\pr_x E)\).\\\addlinespace[2pt]
\(H\longrightarrow \mu\) & Represent the field marginals on true projections. For prime powers lift one digit at a time, then combine the measures by the Chinese remainder theorem.\\\addlinespace[2pt]
\(\mu\longrightarrow 0\in O(Q)\) & Match all primitive expectations. The central obstruction coset contains zero, so some quotient solution lifts.\\\addlinespace[2pt]
\(\Z/M\longrightarrow\FPS_{S(C)}\) & Use common supports for the field tests. Taking central sublayers of prime exponent also gives a square-free modulus directly.\\
\bottomrule
\end{tabularx}
\end{minipage}
\end{center}

\subsection{Pinned consistency and central coordinates}
For a many-sorted instance on \(X\), a width-\(k\) family assigns to each \(|U|\le k\) a set \(S_U\) of
partial assignments satisfying all primitive rows seen on \(U\). We check nullary rows at the outset. A
nonempty stable family over a ring \(R\) has surjective restriction maps \(S_V\to S_U\) for \(U\subseteq V\),
and for each \(s\in S_U\) a compatible family of \(R\)-tables on these sets with \(U\)-marginal \(\delta_s\).
Every such witness has mass one. The union of stable families is stable, extending witnesses by zero.
Equivalently, start with locally legal assignments and delete failures of restriction, one-variable extension
or the pinned linear test until stabilization \cite{oc,trans}. Acceptance means that the empty tuple survives.
A global solution supplies Dirac witnesses at every width.

Suppose each variable sort \(A_x\) has a Mal'tsev operation \(m\), with \(m(u,v,v)=m(v,v,u)=u\), preserving
all primitive relations. Let \(\eta_x\) be central for \(m\), in the sense of the term condition
\(C(1,\eta_x;0)\), and \(Q_x=A_x/\eta_x\). The following coordinate convention will be used for every
occurrence of \(x\). In one sort choose \(o\in A\) and an origin \(o_a\) for each class \(a\), with
\(o_{[o]}=o\). Put \(V=[o]_\eta\). The coordinate of \(u\in a\) is \(m(o,o_a,u)\in V\), with inverse
\(z\mapsto m(o_a,o,z)\).

For completeness, in a term matrix with top row \((a,b)\), bottom row \((c,d)\) and column change in \(\eta\),
centrality gives \(d=m(c,a,b)\). Indeed, combine the matrix, the matrix with both rows \((a,b)\), and the
constant matrix \(b\) entrywise by \(m\). Equality of the two top entries \(b\) implies equality of the bottom
entries. For \(u\mathrel\eta v\) put \(T_{uv}(x)=m(x,u,v)\). Applying the matrix identity to a translation,
and then in each argument of \(m\), gives
\[
\begin{aligned}
 m(x,y,T_{uv}y)&=T_{uv}x,\\
 m(T_{uv}x,y,z)=m(x,y,T_{uv}z)&=T_{uv}m(x,y,z),\\
 m(x,T_{uv}y,z)&=T_{vu}m(x,y,z).
\end{aligned}
\]
These identities give the coordinate bijections and make \(V\) an abelian group with sum \(m(z,o,z')\) and
inverse \(m(o,z,o)\). Moving a translation from the last argument outside the operation gives associativity,
and moving it through the first argument gives commutativity. In \(A_x\simeq Q_x\times V_x\) we obtain
\begin{equation}\label{eq:chart}
 m\bigl((a,z),(b,t),(c,u)\bigr)
      =\bigl(m(a,b,c),\,z-t+u+\tau_x(a,b,c)\bigr).
\end{equation}
Here \(\tau_x\) is the coordinate of \(m(o_a,o_b,o_c)\) and vanishes when the first two or last two arguments agree.

Index constraints by occurrences \(i\), with scopes \(A_i\). In a nonempty fibre over \(a\in\pi R_i\), the
\(V\)-coordinates form a coset of a subgroup of \(\prod_{x\in A_i}V_x\), by closure under the abelian heap. To
compare the subgroups for two labels, apply \(m\) to lifts over \(a,b,b\), with the two lifts over \(b\)
differing by a chosen fibre direction. The output is the lift over \(a\) shifted by the same direction.
Interchange \(a,b\) for equality. Write \(U_i\) for the common subgroup and
\[
 D_i:\prod_{x\in A_i}V_x\longrightarrow W_i=
       \Bigl(\prod_{x\in A_i}V_x\Bigr)/U_i
\]
for the quotient. The upstairs row is \(a\in\pi R_i,\ D_i z=b_i(a)\). Formula~\eqref{eq:chart} gives
\begin{equation}\label{eq:rows}
 b_i(m(a,b,c))=b_i(a)-b_i(b)+b_i(c)
       +D_i\bigl((\tau_x(a_x,b_x,c_x))_{x\in A_i}\bigr).
\end{equation}
The same \(\tau_x\) is used on all overlapping scopes.

\subsection{Permutation labels and the obstruction coset}
Write \(I\) for the instance on the original sorts and \(\pi I\) for the instance obtained by
projecting each row. A tuple \(q\in Q=\operatorname{Sol}(\pi I)\) satisfies every projected row.
For it to lift, one vector \(z=(z_x)_x\) must solve all the fibre equations. Assemble the maps
\(D_i\) into \(D:\prod_xV_x\to W=\prod_i W_i\) by setting \((Dz)_i=D_i(z|_{A_i})\), and put
\[
 O(q)=\bigl[(b_i(q|_{A_i}))_i\bigr]\ \in W/\im D .
\]
Thus \(\pi\operatorname{Sol}(I)=\{q\in Q:O(q)=0\}\), which can be a proper subset of \(Q\).
In the first step below, each surviving local tuple extends in the quotient, possibly to a
different member of \(Q\). The rest of the proof uses those extensions to obtain one \(q\) with
\(O(q)=0\).

\begin{lemma}[Central lifting at a fixed modulus]\label{lem:central}
Fix \(n,r,M\), with \(M>1\), and suppose \(|A_x|\le n\), \(|A_i|\le r\), and \(M V_x=0\) for every \(x\). Let
\(b=b_M(r)\) from Lemma~\ref{lem:digit} for the catalogue of symmetric groups of degrees at most \(n\) and
primitive arity \(r\). Suppose width \(k_Q\) over \(\Z/M\) decides the projected instance with any prescribed
labels on up to \(b\) variables, including the empty pin. Then width \(k_Q+b\) over the same ring decides the
upstairs instance.
\end{lemma}
\begin{proof}
Write \(R=\Z/M\). Suppose a stable family \(S\) survives at width \(k\ge k_Q+b\).

\emph{1. True projections by slicing.}
Fix \(s\in S_U\) with \(|U|\le b\). On \(V\) retain the restrictions of sections on \(U\cup V\) extending
\(s\). These sets have surjective restrictions through \(k-|U|\). To witness a new pin \(t\), choose the old
witness pinned at \(s\cup t\). On \(U\cup V\) keep the summands with value \(s\) on \(U\), then project to
\(V\). Sums over preimages give compatibility and the required Dirac marginal. Pushing this family to the
quotient enforces the labels \(\pi s\). The pinned quotient hypothesis now gives a member of \(Q\) extending
\(\pi s\). In particular \(Q\ne\varnothing\). Choose the witness \(\lambda\) at the empty pin upstairs, and
restrict its tables to width \(b\).

\emph{2. A group with genuine local support.}
The translation monoid on \(Q\) is generated by \(T_{a,b}(u)=m(u,a,b)\) for \(a,b\in Q\), acting
coordinatewise. Take a word with smallest possible image. Its square cannot have smaller image, so the word
permutes its image. A positive power \(e\) fixes that image \(E\) pointwise. Choose \(v\in E\) and let
\(D_x^0=\pr_x E\). For \(q\in Q\), the word \(eT_{v,q}e\) has image contained in \(E\) and of cardinality at
least \(|E|\). Its restriction \(g_q:u\mapsto e(m(u,v,q))\) permutes \(E\). At \(x\) it induces a surjection,
hence a permutation \(g_{x,q_x}\) of \(D_x^0\). The coordinate depends only on \(q_x\), and \(g_q(v)=e(q)\).

Use variable groups \(\Sym(D_x^0)\). On each \(A_i\) impose the setwise stabilizer of \(\pr_{A_i}E\) in the
product action. This is a subgroup, so the auxiliary instance is satisfiable by the identity. Its full
solution subgroup \(H\) contains each \(g_q\). Push \(\lambda\) at every \(U\) along \((q_x,z_x)\mapsto
g_{x,q_x}\), summing over \emph{all} preimages. Such a pushforward commutes with marginalization even when
several labels give the same permutation. Step 1 puts each supported tuple through width \(b\) under a global
\(q\). Thus its image lies in \(H_U=\pr_U H\), a stronger assertion than local preservation of the displayed
stabilizers. Conversely \(g(v)\in Q\) for every \(g\in H\), since \(g_{A_i}(v_{A_i})\in\pr_{A_i} E\subseteq\pi
R_i\) on every primitive row.

\emph{3. One measure for all primitive scopes.}
Apply Lemma~\ref{lem:digit} to these pushed \(R\)-tables. There is a mass-one measure on \(H\) with the
prescribed marginals through \(r\). Send it along \(g\mapsto g(v)\) to obtain a measure \(\mu\) on \(Q\). On
scope \(A_i\) its distribution is exactly that of \(e(q)_{A_i}\) under the label marginal of
\(\lambda_{A_i}\). This equality follows at each point from \(g_{x,q_x}(v_x)=e_x(q_x)\), including collisions.
The width depends only on the catalogue, \(r,M\), throughout this step.

\emph{4. A simultaneous lift.}
For any word \(f\), induction on its length in \eqref{eq:rows} gives
\[
     b_i(fa)=b_i(a)+c_i+D_i\bigl((t_x(a_x))_{x\in A_i}\bigr)
\]
on genuine label tuples, using coordinatewise evaluation on \(A_i\). Begin with zero corrections. Appending
\(T_{\alpha,\beta}\) on the left adds \(b_i(\beta_{A_i})-b_i(\alpha_{A_i})\) to \(c_i\), and adds
\(u\mapsto\tau_x(f_x(u),\alpha_x,\beta_x)\) to \(t_x\). Thus \(t_x\) is a single unary function at \(x\),
independent of the row (cf.\ \cite[Lemma 3.1]{trans}). For \(f=e\), evaluation at \(v=e(v)\) gives
\(c_i=-D_i((t_x(v_x))_{x\in A_i})\). Since \(\lambda\) is supported on legal upstairs rows, \(b_i(q_{A_i})=D_i
z\) there. Step 3 and compatibility of the unary marginals give
\begin{equation}\label{eq:mean}
  \E_\mu b_i
   =D_i\Bigl(\bigl(\E_\lambda z_x+\E_\lambda t_x(q_x)-t_x(v_x)\bigr)_{x\in A_i}\Bigr).
\end{equation}
Each group in this display is killed by \(M\), so multiplication by a weight in \(R\) is well-defined. The
vector of all expected right-hand sides belongs to \(\im D\).

In \eqref{eq:rows} the last terms collectively form
\(D\) of one global vector. Consequently \(O(m(a,b,c))=O(a)-O(b)+O(c)\). Subtracting one point from a nonempty
heap-closed set in an abelian group gives a set closed under addition and inverses. Hence \(O(Q)=o+K\) for a
subgroup \(K\). In this \(M\)-torsion group, every \(R\)-linear combination of its points with total mass one
belongs to \(o+K\). By \eqref{eq:mean} the particular combination \(\sum_q\mu(q)O(q)\) equals zero. Choose
\(q\in Q\) with \(O(q)=0\), then choose \(z\) with \(Dz=(b_i(q_{A_i}))_i\). The tuple \(((q_x,z_x))_x\)
satisfies every upstairs row. Conversely a global solution yields a stable family by its Dirac tables.
\end{proof}

For the triangle, \(D\) sends \(z\) to its three successive differences. Its image is the
kernel of summation on \(\F_2^3\), so summation identifies \(W/\im D\) with \(\F_2\).
Under this identification \(O(q)=q\), recovering the lifting test in the introduction.

\section{Width induction and logical compilation}\label{sec:width}
Fix \(n=|C|\) and the arity \(s\) chosen at the end of Section~\ref{sec:arity}. Throughout the descent use the ring
\[
        R=\Z/M,\qquad M=\prod_{p\in S(C)}p^{\lfloor\log_p n\rfloor}.
\]
We induct on the maximum size \(j\le n\) of a variable sort. The assertion at \(j\) quantifies
over every fixed arity \(h=s^t\), \(t\ge1\), and every primitive arity bound \(r\ge1\).
There is a width at which \(R\)-consistency decides all instances of this size equipped with
an idempotent \(h\)-ary WNU on each sort. These operations, applied coordinatewise, must
preserve each primitive relation. Singleton pins are allowed. The quantifier over \(h\)
will let us change the WNU arity before passing to smaller sorts.

If a variable has empty domain or a nullary constraint is false, reject directly. At \(j=1\)
there is at most one assignment, and width \(\max(1,r)\) sees every row. Now fix \(j\ge2\),
\(h\) and \(r\). Compose the incoming WNU on a complete \(h\)-ary tree of depth \(j!\).
The resulting WNU \(w\) has arity \(h'=h^{j!}\). With all but one leaf set to \(a\), the
original exceptional-input map is iterated \(j!\) times. On at most \(j\) elements that
power reaches every cycle and acts as the identity on it. Thus
\(f_a(u)=w(u,a,\ldots,a)\) satisfies \(f_a^2=f_a\). We call this WNU \emph{special}.
Every prime in \(T=P(n)\setminus S(C)\) still divides \(h'\).

\begin{lemma}[Reduction at a special WNU]\label{lem:descent}
Put \(r'=rj^2\), and fix positive integers \(q,c\). Suppose an unsatisfiable instance with
sorts of size at most \(j\), primitive arity at most \(r\) and a special \(h'\)-ary WNU is
accepted over \(R\) at width \(1+\max\{r',q,c\}\). Then one of the following instances exists.
Both are unsatisfiable, have primitive arity at most \(r'\), and retain an \(h'\)-ary WNU.
\begin{enumerate}
\item Every sort has size less than \(j\), and the instance is accepted at width \(q\).
\item The sorts have size at most \(j\). There is a width-\(c\) stable family \(S\) with
      \(S_{\{x\}}=A_x\) at every variable \(x\), identifying unary tuples with their values.
      The WNU is special, and each sort has a congruence \(\eta_x\) central for this operation,
      i.e.\ satisfying \(C(1,\eta_x;0)\). On a sort of size \(j\) the congruence is nonzero.
      On smaller sorts we may take equality.
\end{enumerate}
\end{lemma}
\begin{proof}
This is the modular sort reduction of \cite[companion, \texttt{positiveStepR}]{rank}, using the
missing-value cover of \cite[Proposition~5.2]{trans}. We recall how the bounds and the
coefficient ring enter. First split a maximal sort that is not subdirectly irreducible
by choosing a separating proper quotient for each unequal pair. The diagonal image records
which quotient values represent one original value. At most \(j^2\) copies per variable
give the bound \(r'\). Push local witnesses to the new scopes by summing over fibres, then
tighten the unary domains and the primitive rows to the greatest surviving supports.
To see closure under the WNU, take the product of witnesses for the input tuples
and push it through the operation. Adjoining their images gives a stable family, so the
greatest supports contain the image tuples.

In the reducible case, slicing at a surviving value gives an accepted obstruction on smaller
sorts. Otherwise the algebraic cover applies to a crucial unsatisfiable weakening whenever
a maximal sort has a noncentral monolith. The missing value in the cover yields a surviving
pin whose class has no extension to a solution of the corresponding quotient.
Slicing at that value and projecting therefore preserves unsatisfiability while shrinking the
sorts with noncentral monoliths. If none were present, this projection is unnecessary.
After tightening, the remaining full-size sorts have nonzero central congruences and all
unary values survive. The one slice in the reduction leaves width at least
\(\max\{r',q,c\}\). Copying a tuple, pushing a table forward and slicing a pinned witness
use only finite sums, products and Dirac tables over \(R\).
\end{proof}

\paragraph{Widths for the induction step.}
The arity \(h'\) is a power of \(s\). Apply the assertion at \(j-1\) with this arity and
bound \(r'\). It supplies a width \(k_<\), which we may take at least \(r'\), for all
such instances, including all choices of singleton pins. Let \(b=b_M(r')\) be the width
in Lemma~\ref{lem:digit} for target and primitive arity \(r'\) and symmetric groups
of degree at most \(n\). Choose
\[
 c=\max\{\,k_<+1,\ k_<+b\,\},\qquad
 k=\max\{3,\,1+\max\{r',k_<,c\}\}.
\]
All these numbers are fixed before an instance is given. Suppose that an unsatisfiable
instance is accepted at width \(k\). In Lemma~\ref{lem:descent} take \(q=k_<\).
The induction hypothesis rules out the first alternative. Write \(I_1,S,\eta\) for
the instance, stable family and congruences in the second.

\paragraph{Quotient solutions through individual labels.}
Every sort of \(I_1/\eta\) has size less than \(j\). Given \(a\in A_x\), slice \(S\) at \(x=a\)
as in Step~1 of Lemma~\ref{lem:central} and push the slice to \(I_1/\eta\). It has width
\(c-1\ge k_<\). Hence there is a global quotient solution taking the class of \(a\) at \(x\).
We use these solutions one at a time, to construct unary maps. Each existence argument
starts from the same width-\(c\) family \(S\).

For \(u\equiv_{\eta_x}v\), suppose \(f_a(u)=f_a(v)\). The WNU identities permit the
exception in any slot. In each slot, centrality then propagates equality to arbitrary choices
in the other slots. Changing the diagonal tuple \((u,\ldots,u)\) to \((v,\ldots,v)\) one
coordinate at a time yields \(u=v\) by idempotence. Thus \(f_a\) is injective on each
central class. On the class of \(a\) it maps that class to itself, so \(f_a^2=f_a\) gives
\(f_a(u)=u\) there. Consequently the minor \(d(x,y,z)=w(x,z,y,\ldots,y)\) is Mal'tsev on
each class.

If \(a\equiv_\eta b\), the identities within the class and the central term condition imply
\[
       d(t,a,a)=d(t,b,b),\qquad d(a,a,t)=d(b,b,t)
\]
for every \(t\) in the sort. Both equalities hold at \(t=a\), and centrality permits changing \(t\). Choose representatives of a quotient solution. Applying \(d(t,a,a)\) with these
representatives at all variables gives an endomorphism of \(I_1\), as does \(d(a,a,t)\).
Indeed, in each row we can replace the representatives by a lift of that row of the quotient
solution. The identities above preserve the output, and \(d\) preserves the row.

\paragraph{A Mal'tsev operation on a retract.}
Among endomorphisms of \(I_1\), minimize the sum of the cardinalities of the coordinate images.
An idempotent power of a minimizer still attains this minimum. Call it \(\rho\), let
\(E_x=\rho_x(A_x)\) and let \(I_2\) be the instance induced on the \(E_x\).
On these sorts put \(\bar d=\rho d\). Fix \(y\in E_x\). A quotient solution through its class
exists by the preceding argument. The two endomorphisms obtained from that solution, followed
by \(\rho\) and restricted to the image, act at \(x\) by
\[
       \lambda_y(t)=\bar d(t,y,y),\qquad \nu_y(t)=\bar d(y,y,t).
\]
Both maps are permutations. A proper coordinate image, after precomposition with \(\rho\),
would give an endomorphism of \(I_1\) with a smaller total image. Also
\(\lambda_y(y)=\nu_y(y)=y\) by idempotence. Since their orders divide \(j!\), the term
\[
       m(x,y,z)=\bar d\bigl(\lambda_y^{j!-1}(x),y,\nu_y^{j!-1}(z)\bigr)
\]
satisfies \(m(x,y,y)=\lambda_y\lambda_y^{-1}(x)=x\) and
\(m(y,y,z)=\nu_y\nu_y^{-1}(z)=z\). It preserves all primitive relations of \(I_2\).

The operation \(w'=\rho w\) is an idempotent \(h'\)-ary WNU on \(I_2\). Whenever
\(|E_x|=j\), \(\rho_x\) is the identity. On that sort \(w'=w\), \(m\) is a term of \(w\),
and the nonzero congruence \(\eta_x\) is central for both operations together. Use this
congruence on each full sort of \(I_2\) and equality on all its smaller sorts.
Each resulting quotient has size less than \(j\) and inherits \(w'\), including on pins.

\paragraph{The primes in a central fibre.}
On a full sort use the abelian group \(V_x\) of Section~\ref{sec:central}, writing \(0\)
for its origin. The central term-matrix identity applies to \(w\) as well as to \(m\),
since \(m\) is a \(w\)-term here. Changing a single argument from \(0\) to \(z\) adds the same
fibre displacement for every choice of the other arguments. Telescoping on the origin class
therefore gives
\[
 w(z_1,\ldots,z_{h'})=\sum_{i=1}^{h'}f_i(z_i),\qquad
 f_i(z)=w(0,\ldots,0,z,0,\ldots,0).
\]
The WNU identities make all \(f_i=f\). On the diagonal we obtain \(h'f(z)=z\), so
multiplication by \(h'\) is surjective, hence injective, on the finite abelian group \(V_x\).
By Cauchy's theorem, \(\gcd(h',|V_x|)=1\). We have \(|V_x|\le n\), and every prime
in \(P(n)\setminus S(C)\) divides \(h'\). Thus every prime of \(V_x\) lies in \(S(C)\)
and its exponent divides \(M\). On a smaller sort the fibre is trivial.

Now push the original family \(S\) through \(\rho\) to \(I_2\) by summing the weights of
all preimages. This preserves its full width \(c\). The terminal quotient on the sorts
just constructed, with any pins on up to \(b\) variables, is decided at \(k_<\) by induction.
Since \(c\ge k_<+b\), Lemma~\ref{lem:central} supplies a solution of \(I_2\). Its inclusion
in \(I_1\) contradicts unsatisfiability. This closes the induction. The two demands on \(c\) are measured from the same stable family.
The unary slice uses \(c-1\) to obtain a quotient solution through a chosen label.
Simultaneous lifting uses the pushforward at width \(c\). Meeting both demands therefore
takes their maximum.

\begin{remark}[Central fibres of prime exponent]
There is also a direct square-free choice \(M_{\rm sf}=\prod_{p\in S(C)}p\). On each full
sort choose any prime \(p_x\mid |V_x|\) and use the nonzero subgroup
\(V_x[p_x]=\{v:p_xv=0\}\). Within each central class, identify elements whose displacement
lies in this subgroup. This defines a congruence for the retained operations. Indeed,
a shift in an input slot induces an output shift independent of the base arguments by
centrality. Successive shifts add, so the induced map on displacements preserves \(p_x\)-torsion.
The new congruence is central as a subrelation of the old one. Its nonzero fibre has exponent
\(p_x\) and its quotient still has size less than \(j\). Different sorts may use different
primes. With equality on smaller sorts, the same induction now works over \(\Z/M_{\rm sf}\).
On any fixed family of supports and for each pin, the Chinese remainder theorem combines
the \(\F_p\)-witnesses entrywise into one \(\Z/M_{\rm sf}\)-witness. This proves the
relational bound directly on common supports. Keeping the original fibres instead gives
the prime-power argument below.
\end{remark}

\paragraph{Square-free compilation.}
Let \(S^R_k(U)\) be the support at \(U\) of the greatest width-\(k\) \(R\)-stable family.
For \(P=S(C)\) write \(S_k^P\) for the greatest family requiring a separate pinned \(\F_p\)-witness for every
\(p\in P\) on the \emph{same} supports. Put \(D_0=\max_{p^a\parallel M}p^{a-1}\). The generic square-free
inclusion \cite[Theorem 3.2]{rank} is
\[
             S^P_{D_0 k}(U)\ \subseteq\ S^{R}_k(U)\
                 \subseteq\ S^P_k(U)\qquad (|U|\le k).
\]
For the first inclusion, nonmembership of a desired pin vector in the column subgroup modulo \(p^a\) gives a
separating character into \(\Z/p^a\). The element \(1+u\) in \(\F_p[u]/(u^{p^{a-1}+1})\) has exact order
\(p^a\). For the expectation, extend the compatible \(\F_p\)-tables to a signed measure on the unrestricted
product of the variable domains. Expanding the character on a sum of context columns reads at most \(p^{a-1}\) nonconstant context
factors per surviving monomial. Their union is visible at width \(D_0k\), where the common support forces each
nonconstant term to vanish in expectation. The second inclusion is reduction modulo \(p\). The conjunction of
the individual tests must be inside the fixed point. Intersecting separately stabilized families gives no
guarantee that a witness for one prime is supported on the tuples retained for the other primes.

At fixed width, local legality, restriction and extension are first-order tests. Marginal, mass and pin
equations give a signed Boolean system \((A^+-A^-)w=b\) with \(b_i\in\{0,1\}\). Introduce \(z_*=1\) and two
unknowns per column, coupled by \(z_j^++z_j^-+z_*=1\). Row \(i\) becomes
\[
       \sum_j A^+_{ij} z_j^+ +\sum_j A^-_{ij} z_j^-
                         +(1-b_i)z_* =1 .
\]
All coefficients are Boolean. With two distinct input elements, fixed tuples over them encode the finite tags.
Inputs of size at most one are treated in FO. Incidence depends on the tags and the represented contexts and
assignments, so reordering an enumeration gives an identical row or column, including in the coupling equations.
On the full tuple power each unused row encodes \(z_*=1\), the conversion of the signed row \(0=0\);
a zero row after conversion would impose \(0=1\). Unused columns have zero coefficients.
Summing weights along each duplicate-column fibre recovers a solution in every characteristic. Conversely,
assign each weight to one representative and zero to the others. One inflationary fixed point deletes failed tuples, testing these Boolean
systems for exactly the primes in \(P\). Comparing the rank of each matrix with its augmentation gives the
corresponding rank sentence. Together with the cases of Section~\ref{sec:arity} this proves
Theorem~\ref{th:crisp}.

\section{General-valued threshold problems}\label{sec:valued}
Fix a finite nonempty domain and a finite language \(\Gamma\) of functions of fixed finite arities with values
in \(\Q\cup\{+\infty\}\). An instance has unordered sorts of variables and occurrences. Each occurrence
specifies a cost symbol, an ordered tuple of arguments (repetitions allowed) and a nonnegative rational
weight. Signed numerators and positive denominators of the rational threshold \(\tau\), and the numerators and
denominators of weights, use ordered binary bit positions. There is no order on variables or occurrences. The
decision asks whether an assignment has total cost at most \(\tau\). We set \(0\cdot(+\infty)=0\) and discard
zero-weight terms before feasibility. A nullary term is included with its stated value. Finite negative costs
are allowed.

A fractional polymorphism of arity \(m\) is a probability distribution \(\omega\) on \(m\)-ary operations such
that, for every basic cost \(\phi\) and every \(m\) feasible tuples \(\boldsymbol a_1,\ldots,\boldsymbol
a_m\),
\[
 \sum_g\omega(g)\phi(g(\boldsymbol a_1,\ldots,\boldsymbol a_m))
                   \le m^{-1}\sum_{i=1}^m\phi(\boldsymbol a_i).
\]
Operations act coordinatewise. The distribution is cyclic if every operation of positive weight is invariant
under cyclic rotation. An operation is supported if it occurs with positive weight in some fractional
polymorphism. The supported operations form a clone \cite[Lemma 2.8]{tz}. An ordinary valued core is the
restriction to a minimum image of a supported unary operation. Its unary supported operations are
permutations. Write \(F^+\) for the relational template on this valued core consisting of all finite-cost
domains and \emph{every crisp singleton}. It is already a rigid relational core.

\begin{mainthm}[Valued threshold spectrum]\label{th:valued}
For every such \(\Gamma\) and every set of primes \(\Omega\),
\[
 \VC(\Gamma)\in\FPR_\Omega\quad\Longleftrightarrow\quad
 \begin{gathered}
 \Gamma\text{ admits a cyclic fractional polymorphism of arity at least two}\\[-1pt]
 \text{and}\quad S(F^+)\subseteq\Omega .
 \end{gathered}
\]
\end{mainthm}

\begin{prop}[The ordinary feasibility core can lose a prime]\label{prop:four}
There is a four-element valued core admitting a binary cyclic fractional polymorphism whose feasibility reduct
has a singleton core, but whose threshold problem requires characteristic three.
\end{prop}
\begin{proof}
On \(D=\F_3\sqcup\{\bot\}\), take the crisp costs for the three relations
\[
 B_k=\{(x,y,z)\in\F_3^3:x+y-z=k\}\cup\{(\bot,\bot,\bot)\},
\]
the three crisp lists \(\{a,\bot\}\), and the everywhere finite cost \(u(x)=[x=\bot]\). A crisp cost is zero
on its relation and infinite elsewhere. On any input \(a\in\F_3\), the fractional inequality for \(u\) forces
each supported unary map to send \(a\) into \(\F_3\). The list at \(a\) then fixes \(a\). The intersection of the
three lists fixes \(\bot\). Hence this language is a valued core. Its feasibility reduct retracts to
\(\{\bot\}\) by the constant map.

Take \(f(x,y)=(x+y)/2\) for \(x,y\in\F_3\) and \(f(x,\bot)=f(\bot,x)=x\), including \(f(\bot,\bot)=\bot\). The midpoint of two field tuples in \(B_k\) still satisfies its field equation.
Pairing a field tuple with \((\bot,\bot,\bot)\) returns the field tuple, and the fallback tuple is fixed. Each list is closed, \(f\) is symmetric, and \(2u(f(x,y))\le u(x)+u(y)\). Thus
the point mass at \(f\) is a cyclic fractional polymorphism.

Replace each row \(R_k^3\) of a system by \(B_k\) and charge \(u\) once per variable. At threshold zero all
variables must lie in \(\F_3\), so acceptance is precisely solvability of the original system. This unordered reduction
rules out \(\FPR_\Omega\) for every \(3\notin\Omega\). In \(F^+\), the pinned row \(B_0(x,0,x)\) itself
selects precisely the field labels. Hence \(F^+\) pp-constructs \(L_3\).
The operation \(f\) preserves the pins, and its balanced square is a quaternary WNU.
This rules out \(2\) by Corollary~\ref{cor:singleprime}. The domain has four elements,
so the size bound leaves only \(3\), and \(S(F^+)=\{3\}\).
\end{proof}

\subsection{Passing to the core and obtaining cyclic distributions}
Let \(A\) be the chosen valued core. A positive power \(e\) of its minimum-image map is an idempotent
retraction onto \(A\) because further powers cannot shrink the minimum image. A supported operation preserves
all feasible tuples and takes optimal assignments of any one instance to optimal assignments whenever the
inputs are optimal, by summing the fractional inequalities. In particular \(e\) takes every finite optimum
into \(A\) without changing its value. Thus an unpinned instance and its restriction to \(A\) have identical
optima, also in the infeasible case.

We use the converse preservation statement of Thapper and \v Zivn\'y \cite[Lemma 2.9]{tz}. It characterizes
the supported operations as the feasibility-preserving operations that preserve the optimal assignments of
every fixed instance. A cyclic supported operation on the original domain yields one on \(A\) by restriction
followed by \(e\). For the converse first apply \(e\) to the inputs and then a cyclic supported operation on
\(A\). In either direction optimal assignments of the relevant instance remain optimal by equality of core and
original optima, so the cited criterion applies. Feasible tuples are preserved in both constructions.

On \(A\), each supported unary permutation preserves the actual cost tables. To see this for a distribution
\(\omega\), restrict a cost \(\phi\) to its feasible tuples. Each permutation in support permutes this finite
set. Summing the unary inequalities over that set gives equality in every row. Thus
\(\sum_h\omega(h)\phi(h\boldsymbol a)=\phi(\boldsymbol a)\). Now sum \(\sum_h\omega(h)(\phi(h\boldsymbol
a)-\phi(\boldsymbol a))^2\) over \(\boldsymbol a\). Permutation invariance of the sum of squares and the row
equalities give zero. Every positive-weight term preserves \(\phi\) pointwise. Conversely each valued
automorphism gives a unary fractional polymorphism by a point mass. The diagonal of a supported operation is
supported by clone closure. Postcomposing each operation in a fractional distribution with the inverse of its
own diagonal permutation therefore yields an idempotent fractional distribution. This preserves cyclicity of
each cyclic operation, and idempotence preserves all crisp pins. Thus one may use the valued expansion \(A^+\)
by singleton pins when testing cyclicity.

For rigid cores, the equivalence between a Taylor operation in the support clone and a cyclic
fractional polymorphism is also \cite[Lemma~2.13]{kkr}. We give the distribution argument since
it explains how a single supported cyclic operation can be used here. Suppose an \(m\)-ary cyclic \(g\) has weight \(\theta>0\) in \(\omega\). Start with the uniform
distribution on projections. From an operation \(h\), form the list of its \(m\) cyclic input rotations in
cyclic order, then apply one independent operation drawn from \(\omega\) to the resulting list. Conditioning
on \(h\), applying the inequality for \(\omega\), and averaging the old inequalities over input rotations
proves that the new distribution is a fractional polymorphism. A cyclic \(h\) stays cyclic under every draw. A
draw of \(g\) makes the composite cyclic for every \(h\). After \(l\) steps noncyclic mass is at most
\((1-\theta)^l\). A convergent subsequence in the finite probability simplex gives a cyclic fractional
polymorphism. The feasible face is rational and therefore admits rational weights. This argument also applies
on the singleton expansion. The cyclic-term theorem of Barto and Kozik \cite{cyclic}
then applies to its idempotent support clone.

\subsection{Feasibility followed by one linear program}
Suppose the right-hand side of Theorem~\ref{th:valued} holds. On \(A^+\) a supported idempotent cyclic
operation preserves \(F^+\), which consequently has a Taylor operation and a WNU polymorphism. By
Theorem~\ref{th:crisp}, feasibility and feasibility with \(x=a\) are definable in the given characteristics.
For the pin one uses the same fixed formula interpreted with a parameter \(x\), once for each fixed \(a\in
A\). Reject an infeasible instance, including a violated nullary row. For each variable \(x\) retain exactly
the labels \(a\) for which the pinned instance is feasible.

This is the \((1,\infty)\)-minimal preprocessing of Kolmogorov, Krokhin and Rol\'inek. For the rigid language
\(A^+\), their Theorems 3.3--3.4 \cite{kkr} identify the true optimum with the basic linear programming value
on these restricted domains. When an occurrence repeats a variable, first identify the repeated
positions and restrict its cost function to that diagonal. Every operation acts coordinatewise
on the diagonal, so the same cyclic fractional polymorphism satisfies the inequalities for the
restricted function. There are only finitely many such identifications for the fixed language.
Use one probability vector per variable and a distribution on the feasible tuples of each
occurrence. Equate the occurrence marginals to the corresponding variable coordinates and set
discarded coordinates to zero. Minimize the
weighted sum of the fixed costs over the occurrence distributions. To obtain exactness for rational
nonnegative weights, multiply by a common positive denominator and duplicate occurrences in the mathematical
instance. Averaging their local distributions recovers the weighted program, so the logical encoding need only
store their binary coefficients.

Add the inequality that the objective be at most \(\tau\). The interpreted rational LP has polynomial bit
length. Its variables are indexed by an input element and fixed tags. Each objective coefficient is an input
weight multiplied by a fixed rational. The threshold test is an explicitly presented LP feasibility test in
\(\FPC\) by Anderson, Dawar and Holm \cite{adh}. Composition with the parameterized pinned queries stays in
\(\FPR_\Omega\). This proves sufficiency.

\subsection{Forcing pins in an unordered threshold reduction}
Wang \cite[Lemma~4.2(iii)]{wang} gives an \(\FPC\) threshold reduction that removes singleton
pins on a valued core. His occurrence weights are nonnegative integers and his costs lie in
\(\Q\cup\{+\infty\}\), including negative rational costs
\cite[\S2.2 and Definition~2.5]{wang}. Here occurrence weights are given as binary rationals.
After discarding zero-weight occurrences, we enforce all pins with one common system of names,
determined up to a valued automorphism. We give the threshold bound explicitly to keep track
of the encoding and of the characteristics used by the reduction.

Introduce a variable \(y_a\) for every \(a\in A\). Form \(B(y)\) by summing \(\phi(y_{a_1},\ldots,y_{a_k})\)
once for each finite tuple of each basic cost of \(A\). A labelling of the \(y_a\) is a map \(h:A\to A\).
Finiteness of \(B(h)\) is equivalent to preservation of feasibility. For each feasibility-preserving \(h\)
outside unary support, the optimum-relation criterion gives an instance and a finite optimum \(\alpha_h\)
which \(h\alpha_h\) fails to attain. In this instance identify each variable \(x\) with \(y_{\alpha_h(x)}\)
and denote the resulting cost by \(G_h(y)\). At the identity it attains its original minimum, and every valued
automorphism attains the same value. At \(h\) its cost is strictly greater.

On feasible maps let \(R_B=\max B-\min B\), and let \(\delta>0\) be the smallest positive finite excess above
the minimum of any of the finitely many \(G_h\) on those maps. Set \(L=1+\lfloor R_B/\delta\rfloor\), or
\(L=1\) if no such excess occurs. Then the fixed anchor
\[
                    J(y)=B(y)+L\sum_h G_h(y)
\]
has as minimizers exactly the valued automorphisms. On them \(B\) takes its identity value. Every other
feasible map misses its own minimum by enough to exceed the entire variation of \(B\), or incurs infinite
cost. Write \(\beta=\min J\).

Given a threshold instance on \(A^+\), implement each pin \(x=a\) by identifying \(x\) with \(y_a\), and
remove the pin occurrence. Incompatible positive pins are decidable directly. Let the fixed integer \(B_0\ge1\) bound the
absolute finite entries of the original cost tables. With \(N\) remaining occurrences and at most \(\ell\)
bits per weight numerator, every finite cost of their sum has absolute value at most \(U=B_0N2^\ell\). If
\(J\) has a positive finite gap \(\epsilon\) above \(\beta\), take
\[
             K=1+\left\lfloor (|\tau|+U)/\epsilon\right\rfloor .
\]
If there is no positive finite gap, take \(K=1\). Add \(KJ\) to the objective and \(K\beta\) to the threshold. Any accepted assignment
has an optimal anchor, since a worse one already exceeds the threshold even after a contribution of \(-U\).
Undo its automorphism on the entire assignment to realize the requested pins. In the other direction use the
identity anchor. The anchor has a fixed number of variables and cost occurrences.
Writing \(\operatorname{bits}(\tau)\) for the binary length of its signed numerator and positive
denominator together, both \(K\) and the new threshold \(\tau+K\beta\) have bit length
\[
 O_\Gamma\bigl(1+\ell+\log_2(N+1)+\operatorname{bits}(\tau)\bigr).
\]
Indeed, \(B_0,\beta\) and any finite positive gap are constants of the language.
Identifications, counts and arithmetic on ordered bits are \(\FPC\)-definable. The reduction
therefore preserves each allowed set \(\Omega\) of rank characteristics. Equality of optima
with the valued core lets us use the same unpinned instance over \(\Gamma\).

\subsection{Necessity of the primes and of cyclicity}
Wang \cite[Lemma~4.3]{wang} reduces \(\CSP(\Delta)\) to \(\VC(\Gamma)\) when every relation
of \(\Delta\) is preserved by the supported operations of \(\Gamma\). We give the two reductions
needed here with the binary weights and thresholds of our input model.

First reduce \(\CSP(F^+)\) to the pinned threshold problem by replacing each feasibility row with its cost at unit
weight, retaining the pins. With \(N\) occurrences the threshold \(B_0 N\) accepts exactly finite feasible
assignments. The anchor removes the pins. A definition for \(\VC(\Gamma)\) thus decides \(\CSP(F^+)\) with the
same characteristics. The relational lower bound gives \(S(F^+)\subseteq\Omega\).

Suppose cyclicity fails. The idempotent support clone of \(A^+\) has no Taylor operation, by the cyclic-term
theorem and the distribution construction above. Start a finite crisp template \(\Delta\) with the feasibility
relations and all pins on \(A\). For each idempotent four-ary candidate satisfying the Siggers identity
\(t(x,y,x,z)=t(y,x,z,y)\) and preserving these relations, choose by \cite[Lemma 2.9]{tz} the
optimal-assignment relation of one fixed instance of \(A^+\) it violates. Include that relation in \(\Delta\).
There are finitely many candidates. Each witness instance has a finite optimum because an identically infinite
objective cannot distinguish a feasibility-preserving operation. Thus the rigid template \(\Delta\) has no
four-ary Siggers polymorphism. The finite idempotent Siggers characterization \cite{kmm} implies that it has
no WNU.

In an input for \(\CSP(\Delta)\), replace each optimum-relation atom by its fixed objective gadget,
identifying the designated variables and using fresh private variables if needed. Replace each basic
feasibility row by its cost. With \(N\) such feasibility rows use \(U_0=B_0N\). Let \(\delta_0\) be the least
positive finite excess of any fixed optimum gadget, if one exists. Scale every gadget by \(K_0=1+\lfloor
2U_0/\delta_0\rfloor\), using \(K_0=1\) when there is no such excess. The threshold is \(K_0\) times the sum
of the gadget minima, with multiplicities, plus \(U_0\). Finite feasibility and simultaneous attainment of all
minima suffice. If any gadget misses its minimum, the total is either infinite or greater than the threshold
even with feasibility contribution \(-U_0\). Shared variables enforce agreement of assignments. Pins in this
construction are removed by the single anchor just proved. Each step is an unordered \(\FPC\) interpretation
with fixed tags and polynomially many bits. Therefore a sentence for the threshold problem would decide
\(\CSP(\Delta)\), contrary to Theorem~\ref{th:crisp} even with all prime operators available. This proves
necessity without a complexity-class separation assumption, and completes Theorem~\ref{th:valued}.

\section{Examples and verification}\label{sec:checks}
\paragraph{Two templates of the same size.}
For \(p=2,3\) let \(m=6/p\). On \(D=\F_p\times\{0,\ldots,m-1\}\) take all singleton relations, the ternary
\(R^p_k\) tested on field coordinates, and the binary relation of equality of colours. The pins make this a
core. Projection onto \(\F_p\) and a fixed-colour section realize \(L_p\) on the field rows. Conversely, solve
the field equations with all field pins in characteristic \(p\). For colours, each connected component of the
equality graph need only be tested for differently pinned colours, which is a reachability test in fixed-point
logic. The two solutions combine coordinatewise. Thus the exact spectrum is \(\{p\}\), independently of the
upper bound of Theorem~\ref{th:crisp}. A WNU takes the field average and the minimum colour, with arity three
for \(p=2\) and four for \(p=3\).

For an example in which a central quotient introduces an auxiliary prime, take colour
equalities along a triangle and a field row \(R^p_0\) on its three vertices. Use the colour as quotient and the field as central
fibre. The product of the field heap and the cyclic colour heap preserves this instance. To realize this heap
as a ternary minor of a WNU, take \(h=9\) for \(p=2\) and \(h=4\) for \(p=3\), so \(h\equiv1\bmod p\), and use
the sum of the field coordinates. On colours return \(c_1-y+c_2\bmod m\) whenever \(c_3=\cdots=c_h=y\). On
other one-exception tuples return the exception, and elsewhere return \(c_1\). These rules agree on the
one-exception evaluations, and the minor \((x,z,y,\ldots,y)\) gives \(x-y+z\) on both coordinates. The
quotient solutions are the constant colours. Every translation permutes them, so \(E=Q\) and \(D_x^0\) is the
whole palette. Each edge requires the permutations at its ends to agree on every colour.
The triangle is connected, and every constant tuple of permutations preserves its edge and field-row
projections. For this choice of central quotient, the auxiliary group in Lemma~\ref{lem:central}
is therefore the diagonal copy of \(\Sym(3)\) for \(p=2\), or of \(\Sym(2)\) for \(p=3\).
In the descent of Section~\ref{sec:width}, the two coordinate kernels of this product WNU are
nonzero congruences with trivial intersection, so the full sort first splits into proper quotients.

\paragraph{What the rank computation tests.}
For a specified solution set \(H\), the columns of the marginal matrix \(A\) index its true local tuples
through \(b\). The rows impose immediate restriction equations, including the empty context. Let \(N_{\rm
low}\) count columns through \(d\), and \(A_{\rm high}\) keep only the other columns. Rank--nullity gives the
dimension of the projected compatible-table space as
\[
       N_{\rm low}-\operatorname{rank}A+\operatorname{rank} A_{\rm high}.
\]
The low marginals of the Dirac measures on \(H\) span the global image. Since this
image is contained in the first space, dimension equality tests all tables, including mass-zero tables, on
that instance. Every input width in Table~\ref{tab:ranks} is strictly smaller than the number of
variables.

For the cyclic rows use \((a,b,a+b,t,t)\). In each of the three nonabelian solvable examples,
let \(\chi:G\twoheadrightarrow C_q\) be the quotient displayed in Table~\ref{tab:ranks}.
Choose \(g_0\in G\) of order \(q\) with \(\chi(g_0)=1\), and use the homomorphic section
\(i(k)=g_0^k\). The solution tuples are
\((g,i(u),i(\chi(g)+u),i(v),i(v))\), with \(g\in G\) and \(u,v\in C_q\).
The
\(A_5\) graph is twisted by conjugation by an odd permutation and has an independent involution parameter in
two further coordinates.

\begin{table}[!htb]
\centering\small
\caption{Dimensions over the indicated primes. A single number denotes equal local and global dimensions. The unequal pair is local/global. Blank cells are untested.}\label{tab:ranks}
\begin{tabular}{@{}lrrrcccc@{}}
\toprule
Variable group and coupling & \(|H|\) & \(d\)&\(b\)&\(p=2\)&\(p=3\)&\(p=5\)&\(p=7\)\\
\midrule
\(C_2\), addition & 8 &2&4&7&8& &\\
\(C_2\), same row & 8 &2&3&\(8/7\)& & &\\
\(C_3\), addition &27&2&4&23&21& &\\
\(C_4\), addition &64&2&4&43&46& &\\
\(S_3\), sign &24&2&4&19&20&20&\\
\(A_4\), quotient by \(V_4\) &108&2&4&68&66& &\\
\(\mathrm{SL}_2(3)\), quotient by \(Q_8\)&216&1&3&30&29& &\\
\(A_5\), twisted diagonal &120&2&3&120&120&120&120\\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

The row with dimensions \(8/7\) uses the parity example of Wu and Peng
\cite[Proposition~2.2]{moments} with \(r=3,d=2\), and duplicates the free coordinate \(t\).
The polynomial \((a+b+c)t\) vanishes on the solution tuples \((a,b,c,t,t)\) with \(c=a+b\)
over \(\F_2\). On each scope of size at most three seeing a copy of \(t\), use the visible
entries of the false parity triple \((1,0,0)\) together with the signed table
\(\delta_1-\delta_0\) on \(t\). If both copies are visible, give them the same value.
At least one parity coordinate is unobserved on each such scope, so every supported tuple
extends. On scopes seeing neither copy use zero. The tables are compatible because the signed
table has mass zero. Their pair marginals give \((a+b+c)t\) expectation one, so they cannot
come from a global measure. Adding a Dirac family gives the same separation at mass one.
At width four the dimensions agree.

\begin{table}[!htb]
\centering\small
\caption{Other exact finite checks in the companion verifier.}\label{tab:finite}
\begin{tabularx}{\linewidth}{@{}L{0.30\linewidth}Y@{}}
\toprule
Construction & Computation\\
\midrule
\(\mathrm{SL}_2(3)/\{\pm I\}\) & All \(24^3=13{,}824\) chart triples satisfy the twist identity. All three quotient involutions lift to order four.\\\addlinespace[2pt]
Nongroup Mal'tsev quotient & Discriminator on two colours times the \(S_3\) heap. The twelve diagonal labels have minimum image six and full stabilizer of order 720. The two obstruction cosets in \(\Z/4\) are \(\{0,2\}\) and \(\{1,3\}\). The row correction is nonzero in 26 of the 72 evaluations (two offsets, twelve labels and three edges).\\\addlinespace[2pt]
Modular moments & Three binary digits and one ternary digit reconstruct the low marginals modulo 24, with 156 nonzero residual entries in the binary recursion.\\\addlinespace[2pt]
Flags and projections & Factor swap permutes the set of 25 ordered point-flag pairs and fixes five individually. Each pair has stabilizer of order \(12^2\) in \(A_5^2\). The cyclic-label examples check 279 normalized measures and the overlapping parity rows give 64 pairs of tables modulo four.\\\addlinespace[2pt]
Relational and valued templates & Both six-element templates satisfy the stated WNU and diagonal-stabilizer checks. In Proposition~\ref{prop:four} each \(B_k\) has nine optimal tuples under the unary charges. The three disjoint rows have \(9^3=729\) optimal tuples together.\\
\bottomrule
\end{tabularx}
\end{table}

A second valued example uses the labels \(0,1,\bot\) on the vertices of a triangle. Each edge
allows \((0,1),(1,0)\) and \((\bot,\bot)\), and each vertex pays one for \(\bot\).
The basic LP puts equal mass on the two unequal bit pairs on every edge and has value zero.
An integral assignment using a bit would have to alternate bits around the triangle, so the
only feasible assignment is \((\bot,\bot,\bot)\). Pinned preprocessing leaves exactly that
assignment and gives value three.

\paragraph{Proof dependencies.}
Table~\ref{tab:scope} distinguishes the input theorems from the claims established in this paper. The group
proof given here develops the finite-group part of the earlier local-moment paper \cite{moments}. Its use of
genuine projections in the permutation step and the restriction of the decision procedure to \(S(C)\) are the
points needed for the present classification.

\begin{table}[!htb]
\centering\small
\caption{Mathematical and computational scope.}\label{tab:scope}
\begin{tabularx}{\linewidth}{@{}L{0.28\linewidth}Y@{}}
\toprule
Source and status & Result used here\\
\midrule
Peer-reviewed algebra and logic & Zhuk's dichotomy and fixed-arity blockers \cite{zhuk,zhuks}, bounded width and its FPC characterization \cite{bk,bkw,br}, cyclic and Siggers terms \cite{cyclic,kmm}, pp-constructions and logical reductions \cite{reflections,do}, and characteristic separation \cite{gp}.\\\addlinespace[2pt]
Valued-CSP and LP results & Finite-valued complexity and definability \cite{tzfinite,dw}, Wang's general-valued FPC classification and reductions \cite{wang}, the support clone and optimal relations \cite{tz}, rigid-core preprocessing and BLP exactness \cite{kkr}, and unordered rational LP in FPC \cite{adh}.\\\addlinespace[2pt]
Goel, 2026 preprint & Bounded-scope membership on \(p\)-groups \cite[Theorem 2.4(1)]{goel}. The earlier Lean~4.35.0 development certifies the polynomial membership statement.\\\addlinespace[2pt]
Peng--Wu, 2026 preprints & The transporter development certifies the integral WNU result \cite{trans}. The prime-field development certifies the earlier positive definability theorem \cite{rank}. The Lean~4.35.0 modules include the noncentral transfer and square-free compilation. First-order CFI ternarization in \cite{rank} is a paper proof.\\\addlinespace[2pt]
Analytic arguments & The general finite-group moment theorem \cite{moments}, the modular-table extension, the exact relational spectrum and the valued classification are analytic proofs. There is no new end-to-end Lean certificate for these results.\\\addlinespace[2pt]
Finite exact arithmetic & The standalone Python verifier checks the instances in Tables~\ref{tab:ranks} and~\ref{tab:finite}. These checks concern finite dimensions, identities and explicit examples.\\
\bottomrule
\end{tabularx}
\end{table}

\FloatBarrier
\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the exact prime-spectrum classification for
finite-domain and valued constraint satisfaction problems, directed the proof strategy, and take
responsibility for the content of the paper. AI assistants (Codex, Claude, and Antigravity) contributed to
proof exploration, independent audit, verification scripting, and manuscript drafting.

\end{document}